\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{curveblue}{RGB}{15,61,126}
\definecolor{lineamber}{RGB}{170,65,16}
\definecolor{axis}{RGB}{80,91,106}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Fermat's Division Rule for Tangents Is False in General},pdfauthor={C. M. Hong},pdfkeywords={Pierre de Fermat, adequality, real algebraic curves, tangent cones, algebraic degree, real conjugates, plane curve singularities, doubling the cube, Lean 4, formal verification},pdfstartview=FitH}
\newtheorem{theorem}{Theorem}
\newtheorem*{corollary}{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[Fermat's Division Rule for Tangents Is False in General]{Fermat's Division Rule for Tangents Is False in General}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026\quad\textsc{doi}\enspace \href{https://doi.org/10.5281/zenodo.25698852}{10.5281/zenodo.25698852}}
\begin{document}
\begin{abstract}
A quartic over $\Q$ has an analytic real graph at a rational point, yet constructing its unique supporting tangent there would double the cube. This contradicts an unrestricted division-only reading of Fermat's 1650 letter to Carcavi. More generally, we determine the least degree of an absolutely irreducible plane curve over $\Q$ with prescribed irrational algebraic slope $m$ as its unique real tangent direction at a rational point. For $n=[\Q(m):\Q]$ the minimum is $n+1$ if $m$ has no other real conjugate and $2n+2$ otherwise. Both admit strict support. A single local graph is possible only in the first case, so its slope is either rational or unconstructible by straightedge and compass. Lean~4 verifies the arithmetic obstruction and the classification in the slope chart.
\end{abstract}
\maketitle
\vspace{-10pt}
\raggedbottom
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}

\subhead{The claim}
On 20 August 1650 Fermat told Carcavi that once the defining relation is free of radicals his method gives
\emph{\guillemotleft\,la tangente tr\`es simplement et par la seule application \`a tous les cas g\'en\'eralement\,\guillemotright{}}
\cite[II, p.~285]{F}. That is, ``the tangent very simply and by application alone, in all cases generally.'' He pairs application with division. Do field operations always suffice?

\begin{theorem}
At $P=(1,1)$ the quartic $F(x,y)=(y-1)^3-(x-1)^3(x+1)=0$ has a unique, strictly supporting tangent of slope $m=\sqrt[3]{2}$ and subtangent $a=1/m$.
\end{theorem}
\begin{proof}
The entire real locus is the graph $f(x)=1+(x-1)\sqrt[3]{x+1}$, analytic near $1$. Its secant slope from $P$ is $\sqrt[3]{x+1}\to m$. For $x\ne1$,
\[
 f(x)-1-m(x-1)=(x-1)(\sqrt[3]{x+1}-\sqrt[3]{2})>0 .
\]
A vertical line cannot support this graph. For any other support, the difference between graph and line has an extremum at $1$, forcing slope $f'(1)$. The $x$-intercept is $1-1/m$.
\end{proof}

\noindent\begin{minipage}[c]{.484\linewidth}
\setlength{\unitlength}{.89pt}
\begin{picture}(220,157)
\footnotesize
\color{axis}\linethickness{0.42pt}
\put(6,25){\vector(1,0){202}}
\put(19,12){\vector(0,1){132}}
\put(211,22){$x$}\put(16,147){$y$}
\put(86,23){\line(0,1){33}}
\put(86,56){\line(1,0){67}}
\put(153,56){\line(0,1){39.058}}
\put(116,45){$1$}\put(158,71){$m$}
\put(32.82,10){\line(0,1){13}}
\put(86,10){\line(0,1){12}}
\put(32.82,14){\line(1,0){53.18}}
\put(59.4,7){\makebox(0,0){$a$}}
\color{curveblue}\linethickness{1.25pt}
\qbezier(19.000,25.000)(25.700,27.076)(32.400,29.646)
\qbezier(32.400,29.646)(39.100,32.214)(45.800,35.192)
\qbezier(45.800,35.192)(52.500,38.169)(59.200,41.497)
\qbezier(59.200,41.497)(65.900,44.824)(72.600,48.458)
\qbezier(72.600,48.458)(79.300,52.092)(86.000,56.000)
\qbezier(86.000,56.000)(92.700,59.908)(99.400,64.064)
\qbezier(99.400,64.064)(106.100,68.219)(112.800,72.602)
\qbezier(112.800,72.602)(119.500,76.984)(126.200,81.576)
\qbezier(126.200,81.576)(132.900,86.168)(139.600,90.955)
\qbezier(139.600,90.955)(146.300,95.741)(153.000,100.710)
\qbezier(153.000,100.710)(159.700,105.678)(166.400,110.818)
\qbezier(166.400,110.818)(173.100,115.958)(179.800,121.260)
\qbezier(179.800,121.260)(186.500,126.562)(193.200,132.018)
\put(149,122){$F=0$}
\color{lineamber}\linethickness{0.95pt}
\qbezier(12.300,13.037)(102.750,65.764)(193.200,118.492)
\put(177,99){tangent}
\color{black}\put(86,56){\circle*{4}}
\put(64,62){$P$}\put(32.82,25){\circle*{2.9}}
\put(153,95.058){\circle*{3.2}}
\end{picture}
\end{minipage}\hfill\begin{minipage}[c]{.506\linewidth}
\textbf{A tangent that doubles the cube.}
One unit to the right of $P$, the tangent has risen by $m$. A cube of edge $m$ has twice the volume of the unit cube.

By Eisenstein at $2$, $T^3-2$ is irreducible. Thus $m$ and $a$ have degree three. Field operations on rational data cannot give either. Nor can a straightedge and compass, since three divides no power of two \cite[Thm.~1.37 and Cors.~1.38--1.39]{M}.
\end{minipage}

\subhead{Fermat's computation}
For a trial subtangent $a>0$, set $x=1-e$ \cite[II, pp.~154--156]{F}. Then
\[
 a^3 F\bigl(1-e,(a-e)/a\bigr)=e^3\bigl((2-e)a^3-1\bigr).
\]
Dividing by $e$ and suppressing terms in $e$ gives $0=0$. Removing the full common power \cite[I, pp.~133--134]{F} gives $2a^3=1$. Division alone cannot solve it.

\begin{corollary}
If an absolutely irreducible plane curve over $\Q$ is locally a single differentiable real graph at a rational point, its slope there is either rational or unconstructible by straightedge and compass from a unit segment.
\end{corollary}
\newpage
\section*{Why a quartic is necessary}

The cubic $Y^3=2X^3$ has the desired real slope, but its real locus is a line and it factors over $\mathbb C$. We require absolute irreducibility. We also distinguish a tangent to one branch from a direction shared by all real secants in the limit.

Translate the rational point to the origin. Write the rational polynomial of total degree $d$ and multiplicity $r$ in homogeneous parts, evaluated on $(X,Y)=(h,sh)$, as
\begin{equation}\label{row}
 F(h,sh)=h^r\left(H(s)+h\sum_{j=0}^{d-r-1}h^j B_j(s)\right),
 \qquad H\ne0,\qquad \deg H\le r .
\end{equation}
A finite limiting slope $m$ gives the \emph{unique real tangent direction} here if for every $\epsilon>0$ all sufficiently near real points on the curve satisfy
\[
 |Y-mX|\le\epsilon |X|.
\]
This condition excludes a second branch with vertical tangent. A differentiable graph through the origin with derivative $m$ satisfies it.

\begin{theorem}
Let $F$ in \eqref{row} be absolutely irreducible with $d>1$. For any finite limiting secant slope $m$ we have $[\Q(m):\Q]\le r\le d-1$. If the direction is unique and $r$ is even, then
\[
 2[\Q(m):\Q]\le r .
\]
Hence an irrational slope in a unique real tangent direction requires $d\ge4$.
\end{theorem}

\begin{proof}
Along secants with $h\ne0$ and $s\to m$ as $h\to0$, divide \eqref{row} by $h^r$ and pass to the limit. Then $H(m)=0$. The minimal polynomial $p$ of $m$ divides $H$. If $r=d$, the polynomial $F(X,mX)$ vanishes identically, so $Y-mX$ divides $F$ over $\mathbb C$, a contradiction.

Suppose $r$ is even and the direction is unique. Fix $u>0$. For small $h>0$ the segment
\[
 Y=mX+uh,\qquad -h\le X\le h
\]
misses the curve. Indeed, $uh>(u/2)|X|$ throughout the segment. Thus $F$ has the same sign at both ends. Their slopes from the origin are $m-u$ and $m+u$. Divide the two values by $(-h)^r$ and $h^r$, respectively, and let $h$ decrease to zero. It follows that
\[
 H(m-u)H(m+u)\ge0.
\]
Dividing by $u^2$ and letting $u$ decrease to zero gives $-H'(m)^2\ge0$. Hence $H'(m)=0$. Write $H=pq$. Since $p'(m)\ne0$ in characteristic zero, $q(m)=0$, so $p^2$ divides $H$. This proves the even bound. For $d\le3$ we have $r\le2$, and both possible multiplicities give degree one.
\end{proof}

\subhead{Regular points}
If $r=1$, then $H(T)=u+vT$. Every finite slope equals $-u/v$ when $v\ne0$, and none exists when $v=0$. Here division suffices. Both first partial derivatives vanish at the quartic's rational point, even though its real graph is analytic. Merely requiring a single smooth real arc would therefore leave the counterexample intact.

\subhead{Sharpness for odd multiplicities}
For odd $n\ge3$ take $F_n=Y^n-X^n(X+2)$. Eisenstein at $X+2$ over $\mathbb C[X]$ proves absolute irreducibility. The real graph $Y=X\sqrt[n]{X+2}$ is analytic near zero and strictly supported there by the same sign argument as in Theorem~1. The slope has degree $n$ since $H(T)=T^n-2$ is Eisenstein at $2$. Thus $r=n=d-1$. Translating by $(1,1)$ for $n=3$ gives Theorem~1 and proves minimality.

Every nonzero rational polynomial vanishing along this arc must have multiplicity at least $n$, since its first homogeneous part must also vanish at $(1,\sqrt[n]{2})$. Even the parametrization $X=t^n-2$, $Y=tX$ requires the missing root as the parameter at the origin.
\newpage
\section*{Prescribing the slope}

The least degree depends on the real conjugates of the slope. In particular $\sqrt2$ requires a sextic, whereas $\sqrt[3]2$ needs only a quartic.

\begin{theorem}\label{classification}
Fix a real algebraic irrational $m$ with monic minimal polynomial $p\in\Q[T]$ of degree $n$. Among absolutely irreducible plane curves over $\Q$ having a rational point with unique real tangent direction of slope $m$, the least total degree is
\[
 D(m)=\begin{cases}
 n+1&\text{if $m$ is the only real zero of $p$,}\\
 2n+2&\text{if $p$ has another real zero.}
 \end{cases}
\]
Both minima are attained with strict local support.
\end{theorem}

\subhead{Lower bound}
Write $H=p^kq$ with $p\nmid q$ in \eqref{row}. Every real zero of $p$ has order exactly $k$ in $H$, since $p$ is separable and $q$ is nonzero at every conjugate. A sign change of $H$ forces a real limiting direction \cite[Lemma~5.4]{GH}. Indeed, choose slopes on opposite sides arbitrarily close to the zero with opposite signs of $H$. For all sufficiently small positive $h$, the two signs persist after adding the higher terms in \eqref{row}. The intermediate value theorem supplies intervening secants.

If $\beta\ne m$ is another real conjugate, $k$ must therefore be even. Thus $r\ge 2n$. Theorem~2 leaves just $d=2n+1$ to exclude below the claimed minimum. In this case $r=d-1$ and
\[
 F(x,sx)=x^r(H(s)+xB(s)).
\]
We have $B(\beta)\ne0$, since otherwise the entire line $Y=\beta X$ would be a component. As $s\to\beta$ avoiding the roots of $H$, take $x=-H(s)/B(s)$. Then $(x,sx)$ tends to the origin with limiting slope $\beta$, a contradiction. This is projection from a point of multiplicity $d-1$ \cite{J}. For one real root, $d\ge n+1$ already follows from Theorem~2.

\subhead{Construction with one real root}
Put $P(X,Y)=X^np(Y/X)$ and take
\[
 F(X,Y)=P(X,Y)-X^{n+1}.
\]
The chart $Y=sX$ gives $x=p(s)$. All slopes near the origin are bounded since $|p(s)|\to\infty$ with $|s|$, and they converge to $m$. Conversely $s\to m$ supplies such points. Since $p'(m)\ne0$, local inversion gives an analytic graph. The difference $y-mx=(s-m)p(s)$ has a fixed strict sign near the point. The chart equation $x-p(s)$ is irreducible over $\mathbb C$ and $F(0,Y)=Y^n$ excludes a vertical factor. The choice $p(T)=T^3-2$ gives precisely our translated quartic.

\subhead{The field of graph slopes}
The graph restriction proved below, the preceding construction and rational lines identify the slopes in the corollary exactly. They form the \emph{monoreal closure} of $\Q$ in the real algebraic numbers \cite[Def.~1.11 and Prop.~1.12]{FMQ}. Indeed, a real algebraic number is monoreal over $\Q$ precisely when its minimal polynomial has just one real root. The number of such roots is the same in every real closed extension of $\Q$.

\subhead{The polynomial chart}
For clarity, the chart argument in both constructions uses the isomorphism
$\mathbb C[X,X^{-1},Y]\simeq\mathbb C[X,X^{-1},s]$ given by $Y=Xs$. Removing powers of $X$ preserves irreducibility here because neither the original equation nor the reduced chart equation is divisible by $X$.

More explicitly, write $W(x,s)=x^{-r}F(x,sx)=\sum_i x^iH_i(s)$. The data are $H_0\ne0$, $\deg H_i\le r+i$, with equality for at least one nonzero row. The equality means that $X$ does not divide $F$. Conversely, replacing $x^is^j$ by $X^{r+i-j}Y^j$ recovers the polynomial. Its degree is $r+\deg_x W$ and its multiplicity is $r$. This is the representation used in the formal proof.

\newpage
\section*{Selecting one real conjugate}

\subhead{Construction with several real roots}
Choose rational $a<m<b$ with $b-a<1$ and $p'$ nonzero throughout $[a,b]$. Put $G(s)=(s-a)(b-s)$ and take
\[
 F(X,Y)=(P(X,Y)-X^{n+1})^2-X^{2n}(Y-aX)(bX-Y).
\]
The multiplicity is $2n$, the degree is $2n+2$ and $F(0,Y)=Y^{2n}$. For $x\ne0$, division by $x^{2n}$ gives the equation
\begin{equation}\label{window}
 Q(x,s)=(p(s)-x)^2-x^2G(s)=0,\qquad s=y/x .
\end{equation}
The quadratic equation after projection is classical \cite{SS,SST}. The construction $f^2-h$ for selecting directions occurs in Ferrarotti, Fortuna and Wilson \cite[Prop.~2.3]{FFW}. Here the rational interval selects a single real conjugate at the minimum possible degree.

\subhead{Absolute irreducibility}
The coefficients $p^2,-2p,1-G$ are relatively prime in $\mathbb C[s]$. Indeed $p$ is irreducible over $\Q$ and $1-G(m)>0$, so a B\'ezout identity over $\Q$ persists over $\mathbb C$. The discriminant $4p^2G$ is not a square in $\mathbb C(s)$ because $a$ and $b$ are simple zeros. Gauss's lemma now proves irreducibility of $Q$. Equivalently, after the change $x\mapsto x+p(s)$, Eisenstein applies at $s-a$.

\subhead{Real points and support}
Equation~\eqref{window} forces $s\in[a,b]$. There $0\le G(s)<1$ and
\[
 x=\frac{p(s)}{1\pm\sqrt{G(s)}},\qquad y=sx.
\]
As $x\to0$, $p(s)\to0$, so compactness forces $s\to m$. Both signs give actual secants. On either branch $y-mx=x(s-m)$ has the sign of $(s-m)p(s)$, the same on both sides near $m$. This proves strict support and completes Theorem~\ref{classification}. The construction also works when $p$ has one real root. Thus the even bound $2n\le r$ is sharp for every prescribed irrational algebraic slope.

\subhead{An explicit sextic}
For $m=\sqrt2$, take $p=T^2-2$, $a=1$, $b=3/2$. The resulting curve
\[
 (Y^2-2X^2-X^3)^2=X^4(Y-X)(\tfrac32 X-Y)
\]
has two real branches sharing one tangent. The other algebraic direction $-\sqrt2$ is absent from its real limiting secants.

\subhead{When the real locus is a single graph}
Under the hypotheses of Theorem~\ref{classification}, a single graph is possible exactly in the first case. For necessity, assume only that each small nonzero $x$ gives at most one nearby point.

If $p$ has another real root, the exponent $k$ in $H=p^kq$ is even. Fix $u>0$ small enough that $H(m\pm u)$ have the same nonzero sign. Both $W(x,m\pm u)$ retain that sign for all $|x|<\delta$ with $\delta$ sufficiently small. For any such $x\ne0$, an opposite sign between the endpoints would give two roots in $s$, hence two nearby points. Thus $W$ has one weak sign throughout $0<|x|<\delta$, $|s-m|<u$. At a zero $(x_0,s_0)$ in this open set, $x\mapsto W(x,s_0)$ has a local extremum, so $W_x(x_0,s_0)=0$.

Since $W$ is irreducible of positive $x$-degree, it is coprime to $W_x$ over $\Q(s)$. Clearing denominators gives $AW+BW_x=c(s)\ne0$. Hence these secant slopes belong to a finite set. Along a sequence tending to the prescribed direction they must eventually equal $m$. Then $W(x,m)$ has infinitely many zeros, forcing a line component.

\subhead{Proof of the corollary}
A line over $\Q$ has rational finite slope. Otherwise Theorem~2 gives algebraicity. Differentiability gives a unique limiting direction. For an irrational slope the graph restriction leaves $m$ as its only real conjugate. The other conjugates occur in nonreal pairs, so the degree is odd and greater than one. A constructible number has degree a power of two \cite[Cor.~1.38]{M}, a contradiction.\hfill$\square$
\newpage
\section*{How far does the objection reach?}

\subhead{What elimination can hide}
Positive radicands alone do not ensure a linear term. At $(1,1)$ the graph $y=1+\sqrt[3]{x+1}-\sqrt[3]{2x}$ has slope $-\sqrt[3]{2}/6$. Eliminating the roots gives $(u^3+x-1)^3+54x(x+1)u^3=0$, where $u=y-1$. For $x=1+h$ and $u=sh$ the first nonzero row is $1+108s^3$. The radical lengths at the point would already supply the missing cube root. The quartic requires no elimination.

\subhead{Reading the letter}
Fermat's accompanying treatise illustrates application by isolating a first-degree unknown as a quotient \cite[I, p.~183]{F}. On p.~286 of the letter he returns to simple application for tangents and adds that overdetermined problems are solved \emph{\guillemotleft\,aussi par la seule division\,\guillemotright{}} (``also by division alone''). The word \emph{aussi} strengthens the arithmetic reading. The explicit clause about avoiding root extraction modifies the latter problems.

Roberval warned Fermat about two possible tangents in 1638 \cite[II, pp.~150--151]{F}. The editors tentatively connect the warning to the double point of the folium. Fermat discusses parallel tangents and changes of intercept \cite[II, pp.~157--158]{F}, while his folium quotient is undefined at the origin. The letter of 1650 gives no explicit regularity condition. Its generality may concern classes of curves, and an ordinary-point convention is plausible.

\subhead{Earlier work}
Mahoney regarded repeated division as unnecessary in Fermat's worked problems \cite[p.~165]{H}, as quoted in \cite[n.~13]{K}. Giusti reconstructs a radical extremum calculation requiring division by $E^2$ \cite[pp.~74--75]{G}. Our polynomial tangent calculation requires $e^3$ before a nontrivial equation survives. Rolle's 1702 quartic had two tangents at a double point \cite[\S3]{B}. The tangent-cone method is classical. Grobber's quartic $x^3+x^4+y^3=0$ \cite{GR} has rational slope $-1$ at the origin. We found no earlier use of the cube-doubling obstruction against the Carcavi passage.\par

\smallskip\noindent{\footnotesize\raggedright\textbf{Formal verification.} The embedded archive \texttt{Fermats\_Division\_Rule\_for\_Tangents\_Is\_False\_in\_General\_Lean.zip} contains the Lean 4.37.1 proofs (also at \href{https://doi.org/10.5281/zenodo.25698852}{Zenodo 10.5281/zenodo.25698852}). See \texttt{divisionRuleFalse}, \texttt{minimalDegree} and \texttt{Chart.classification} for the obstruction and degree bounds, and \texttt{Chart.graphRestriction} and \texttt{Chart.analyticGraph} for the graph results. The proofs use the polynomial chart of \eqref{row}. The corollary follows in the text by conjugate pairing and the necessary condition for constructibility \cite{M}.\par}
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}